\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Answers to three questions on the Parikh-de-Bruijn grid}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{question}{Question}

\newcommand{\PV}{\mathcal Q}
\newcommand{\one}{\mathbf 1}
\newcommand{\mincov}{\mathrm{mincov}}
\newcommand{\covset}{\mathrm{covset}}
\newcommand{\ex}{\mathrm{ex}}
\newcommand{\file}[1]{\texttt{#1}}

\title[Three questions on the Parikh-de-Bruijn grid]{Answers to three questions on the Parikh-de-Bruijn grid}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
The Parikh vector of a word counts how often each letter occurs in it. A word over an alphabet with $\sigma$ letters
is called $k$-covering if every vector of $\sigma$ nonnegative integers with sum $k$ is the Parikh vector of one of its
factors. We answer three questions of Burcsi, Lipt\'ak and Smyth (2017) about these words. (1) A $k$-covering word can
miss many of the vectors with sum $k-1$. For fixed $\sigma\ge2$ the least possible share of those that occur tends to
$1/(\sigma-1)$ as $k\to\infty$. (2) Every word has a set of numbers $k$ for which it is $k$-covering. For $\sigma\ge3$
a finite set $K$ of positive integers arises in this way if and only if $K=\emptyset$, $K=\{1\}$ or
$\{1,2\}\subseteq K$. (3) If $\sigma$ is a multiple of $3$, the shortest $3$-covering words have length
$\binom{\sigma+2}3+\frac{2\sigma}3$. This follows quickly from a theorem of Chen, Wong, Lo and Wong on cyclic words in
which no multiset of three letters is repeated. For three letters we also find the exact minimum in (1): it is
$\lceil(k^2+3k+6)/4\rceil$ of the $k(k+1)/2$ vectors, for every $k\ge3$.
\end{abstract}

\maketitle

\section{Introduction}

Let $\Sigma$ be an alphabet with $\sigma$ letters, the first of which are called $a$, $b$, $c$. The \emph{Parikh
vector} of a word over $\Sigma$ has one entry for every letter, which counts how often this letter occurs in the word.
Its \emph{order} is the sum of its entries, that is, the length of the word. Let $\PV(k,\sigma)$ be the set of all
Parikh vectors of order $k$. These are the vectors of $\sigma$ nonnegative integers with sum $k$, so
$|\PV(k,\sigma)|=\binom{\sigma+k-1}k$. For a word $w$ let $\Pi_k(w)$ be the set of the Parikh vectors of all factors of
length $k$ of $w$. Burcsi, Lipt\'ak and Smyth \cite{BLS} call $w$ \emph{$k$-covering} if $\Pi_k(w)=\PV(k,\sigma)$.

For example, the factors of length $3$ of the word $abbbcccaaabc$ over three letters are $abb$, $bbb$, $bbc$, $bcc$,
$ccc$, $cca$, $caa$, $aaa$, $aab$ and $abc$. Their Parikh vectors, written without commas, are $120$, $030$, $021$,
$012$, $003$, $102$, $201$, $300$, $210$ and $111$. These are all ten elements of $\PV(3,3)$, so the word is
$3$-covering \cite[Table 1]{BLS}. It is also $1$-covering and $2$-covering, but it is not $k$-covering for any $k\ge4$,
because $aaaa$ is not a factor.

We write $e_x$ for the Parikh vector of a single letter $x$, and $p_x$ for the entry of a vector $p$ that belongs to
$x$. If $p=q+e_x$, then $q$ is called a \emph{child} of $p$, and $p$ a \emph{parent} of $q$. Every $q$ has exactly
$\sigma$ parents, and the children of $p$ are the vectors $p-e_x$ with $p_x\ge1$. Two vectors $q$ and $q'=q-e_x+e_y$ with
$x\ne y$ are called \emph{neighbors}. Then $q+e_y$ is their only common parent. Any two different children of the same
vector are neighbors. The \emph{Parikh-de-Bruijn grid} of \cite{BLS} is the graph on $\PV(k,\sigma)$ in which neighbors
are joined. When a window of length $k$ moves along a word letter by letter, its Parikh vector stays the same or changes
to a neighbor. For three letters the grid is a triangular part of the triangular lattice, see Figure~\ref{fig:grid}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x={(1.04cm,0cm)},y={(0.52cm,0.9cm)}]
  \fill[black!18] (0,1)--(1,1)--(1,0)--cycle;
  \foreach \i in {0,1,2} \draw[black!45] (0,\i)--({3-\i},\i) (\i,0)--(\i,{3-\i}) ({3-\i},0)--(0,{3-\i});
  \node[fill=white,inner sep=1.5pt] at (0,0) {\scriptsize 300};
  \node[fill=white,inner sep=1.5pt] at (1,0) {\scriptsize 210};
  \node[fill=white,inner sep=1.5pt] at (2,0) {\scriptsize 120};
  \node[fill=white,inner sep=1.5pt] at (3,0) {\scriptsize 030};
  \node[fill=white,inner sep=1.5pt] at (0,1) {\scriptsize 201};
  \node[fill=white,inner sep=1.5pt] at (1,1) {\scriptsize 111};
  \node[fill=white,inner sep=1.5pt] at (2,1) {\scriptsize 021};
  \node[fill=white,inner sep=1.5pt] at (0,2) {\scriptsize 102};
  \node[fill=white,inner sep=1.5pt] at (1,2) {\scriptsize 012};
  \node[fill=white,inner sep=1.5pt] at (0,3) {\scriptsize 003};
\end{tikzpicture}
\hspace{0.9cm}
\begin{tikzpicture}[x={(0.66cm,0cm)},y={(0.33cm,0.572cm)}]
  \foreach \i in {0,1,2,3,4} \draw[black!35] (0,\i)--({5-\i},\i) (\i,0)--(\i,{5-\i}) ({5-\i},0)--(0,{5-\i});
  \foreach \p in {(3,0),(1,1),(3,1),(0,2),(1,3),(2,3)} \filldraw[fill=white,draw=black!60] \p circle (1.8pt);
  \foreach \p in {(0,0),(1,0),(0,1),(2,0),(2,1),(1,2),(0,3),(4,0),(2,2),(0,4),(5,0),(4,1),(3,2),(1,4),(0,5)}
    \fill \p circle (2.3pt);
\end{tikzpicture}
\hspace{0.9cm}
\begin{tikzpicture}[x={(0.47cm,0cm)},y={(0.235cm,0.407cm)}]
  \foreach \i in {0,1,2,3,4,5,6,7} \draw[black!35] (0,\i)--({8-\i},\i) (\i,0)--(\i,{8-\i}) ({8-\i},0)--(0,{8-\i});
  \draw[black!55,line width=1.2pt] (1,1)--(6,1)--(1,6)--cycle;
  \draw[black!55,line width=1.2pt] (2,2)--(4,2)--(2,4)--cycle;
  \foreach \p in {(2,0),(4,0),(6,0),(3,1),(5,1),(0,2),(1,2),(3,2),(6,2),(4,3),(0,4),(1,4),(4,4),(2,5),(0,6),(2,6)}
    \filldraw[fill=white,draw=black!60] \p circle (1.5pt);
  \foreach \p in {(0,0),(1,0),(3,0),(5,0),(7,0),(8,0),(0,1),(1,1),(2,1),(4,1),(6,1),(7,1),(2,2),(4,2),(5,2)}
    \fill \p circle (2.1pt);
  \foreach \p in {(0,3),(1,3),(2,3),(3,3),(5,3),(2,4),(3,4),(0,5),(1,5),(3,5),(1,6),(0,7),(1,7),(0,8)}
    \fill \p circle (2.1pt);
\end{tikzpicture}
\caption{Left: the grid for three letters and order $3$. The corners of the gray triangle are the children of $211$.
Middle and right: the sets $V_6\subseteq\PV(5,3)$ and $V_9\subseteq\PV(8,3)$ of Section~\ref{sec:exact}, drawn in black,
with $15$ of $21$ and $29$ of $45$ vectors. The thick triangles bound the parts $W_5$ and $W_2$ of $V_9$.}\label{fig:grid}
\end{figure}

If $\sigma\le2$ or $k\le3$, then every $k$-covering word is also $(k-1)$-covering, but for all $\sigma\ge3$ and $k\ge4$
there are $k$-covering words that are not \cite[Propositions 2 and 3]{BLS}. Section 3 of \cite{BLS} asks three questions.

\begin{question}\label{q:share}
Let $\mincov(k,\sigma)$ be the minimum of $|\Pi_{k-1}(w)|/|\PV(k-1,\sigma)|$ over all $k$-covering words $w$. What is its
lower limit for $k\to\infty$, and is it a limit?
\end{question}

\begin{question}\label{q:covset}
Let $\covset(w)$ be the set of all $k$ for which $w$ is $k$-covering. Which finite sets are of this form?
\end{question}

\begin{question}\label{q:length}
How long are the shortest $3$-covering words if $\sigma\ge6$ is a multiple of $3$? (For all other $\sigma$ their length is
$\binom{\sigma+2}3+2$ by \cite[Proposition 5]{BLS}.)
\end{question}

For Question~\ref{q:covset} and $\sigma\ge3$ the authors note that $\covset(w)$ contains $2$ if it contains $3$, and $1$ if
it contains $2$, and that these two conditions may be sufficient. Here are our answers.

\begin{theorem}\label{thm:share}
Let $\sigma\ge2$ and $k\ge2$. Every $k$-covering word $w$ over an alphabet with $\sigma$ letters satisfies
\begin{equation}\label{eq:bound}
  |\Pi_{k-1}(w)|\ \ge\ \frac{|\PV(k,\sigma)|-1}{\sigma-1}\ \ge\ \frac{|\PV(k-1,\sigma)|}{\sigma-1}.
\end{equation}
For fixed $\sigma$ we have $\mincov(k,\sigma)=\frac1{\sigma-1}+O(\frac1k)$. So the limit in Question~\ref{q:share} exists and is
$1/(\sigma-1)$.
\end{theorem}

\begin{theorem}\label{thm:covset}
Let $\sigma\ge3$. A finite set $K$ of positive integers is equal to $\covset(w)$ for some word $w$ over an alphabet with
$\sigma$ letters if and only if $K=\emptyset$, $K=\{1\}$ or $\{1,2\}\subseteq K$.
\end{theorem}

So the two conditions above are not sufficient. For example, the set $\{4\}$ satisfies them.

\begin{theorem}\label{thm:length}
Let $\sigma$ be a multiple of $3$. The shortest $3$-covering words over an alphabet with $\sigma$ letters have length
$\binom{\sigma+2}3+\frac{2\sigma}3$.
\end{theorem}

The lower bound in Theorem~\ref{thm:length} is contained in \cite[Theorem 4]{BLS}. The upper bound follows in a few lines
from a theorem of Chen, Wong, Lo and Wong \cite[Theorem 4]{CWLW} on the opposite problem: how long can a cyclic word be in
which no multiset of three letters occurs twice? For three letters we can say more than Theorem~\ref{thm:share}.

\begin{theorem}\label{thm:three}
Let $k\ge3$. The smallest possible value of $|\Pi_{k-1}(w)|$ for a $k$-covering word $w$ over three letters is
$\lceil(k^2+3k+6)/4\rceil$.
\end{theorem}

We have not found earlier work on Questions~\ref{q:share} and~\ref{q:covset}.

\section{Words and connected sets}\label{sec:words}

We call a set of Parikh vectors of the same order \emph{connected} if it induces a connected subgraph of the grid. By
\cite[Theorem 2]{BLS} the nonempty connected sets are exactly the sets $\Pi_k(w)$. For covering words we need a little more.
We say that $V\subseteq\PV(k-1,\sigma)$ \emph{serves} $p\in\PV(k,\sigma)$ if $p$ has two different children in $V$, or if $p$
has a child $p-e_x$ in $V$ with $p_x\ge2$.

\begin{lemma}\label{lem:words}
Let $k\ge2$ and $V\subseteq\PV(k-1,\sigma)$. There is a $k$-covering word $w$ with $\Pi_{k-1}(w)=V$ if and only if $V$ is
connected and serves every $p\in\PV(k,\sigma)$.
\end{lemma}

\begin{proof}
Let $w$ be $k$-covering and $V=\Pi_{k-1}(w)$. Then $V$ is connected. Let $u$ be a factor of $w$ with the Parikh vector
$p\in\PV(k,\sigma)$, the first letter $x$ and the last letter $y$. If we remove the first or the last letter of $u$, we see
that $p-e_x$ and $p-e_y$ are in $V$. For $x\ne y$ these are two different children of $p$, and for $x=y$ we have $p_x\ge2$.

Now let $V$ be connected and serve every $p\in\PV(k,\sigma)$. We begin with a word of length $k-1$ whose Parikh vector is in
$V$ and append letters. Let $u=u_1\cdots u_{k-1}$ be the last $k-1$ letters at some moment, and let $q$ be the Parikh vector
of $u$. If we append $u$ once more, then all new factors of length $k-1$ are cyclic shifts of $u$ with the Parikh vector
$q$, and the new factors $u_i\cdots u_{k-1}u_1\cdots u_i$ of length $k$ have the vectors $q+e_x$ for all $x$ with $q_x\ge1$.
We call this a \emph{turn} at $q$. If we append $u_1\cdots u_{i-1}y$ instead, where $u_i=x\ne y$, then the last $k-1$ letters
get the Parikh vector $q'=q-e_x+e_y$, and the last $k$ letters get the vector $q+e_y$, the common parent of $q$ and $q'$. All
other new factors of length $k-1$ still have the vector $q$. We call this a \emph{move} from $q$ to its neighbor $q'$.

Since $V$ is connected, we can make a turn at every element of $V$ and a move between any two neighbors in $V$ without
leaving $V$. This gives a word $w$ with $\Pi_{k-1}(w)=V$. Let $p\in\PV(k,\sigma)$. If $p$ has a child $q=p-e_x$ in $V$ with
$p_x\ge2$, then $q_x\ge1$, and $p$ occurs in the turn at $q$. Otherwise $p$ has two different children in $V$, and $p$ occurs
in the move between them. So $w$ is $k$-covering.
\end{proof}

\section{The first question}\label{sec:share}

\begin{proof}[Proof of \eqref{eq:bound}]
Let $w=w_1\cdots w_n$ be $k$-covering and $V=\Pi_{k-1}(w)$. Let $G$ be the bipartite graph with the vertex classes $V$ and
$\PV(k,\sigma)$ in which every $q\in V$ is joined to its parents. Let $q_t$ and $p_t$ be the Parikh vectors of the factors
of length $k-1$ and $k$ that begin with $w_t$. Both $q_t$ and $q_{t+1}$ are children of $p_t$, so
$q_1,p_1,q_2,p_2,\dots,p_{n-k+1},q_{n-k+2}$ is a walk in $G$. It visits all vertices, because $w$ is $k$-covering. Hence $G$
is connected. It has $|V|+|\PV(k,\sigma)|$ vertices and $\sigma|V|$ edges, and therefore
\begin{equation}\label{eq:edges}
  \sigma|V|\ \ge\ |V|+|\PV(k,\sigma)|-1 .
\end{equation}
This is the first inequality in \eqref{eq:bound}. The second one holds because
$|\PV(k,\sigma)|-|\PV(k-1,\sigma)|=\binom{\sigma+k-2}k\ge1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:share}]
For $\sigma=2$ the bound \eqref{eq:bound} says that $\mincov(k,2)=1$. Let $\sigma\ge3$ and $k>\sigma$. The constants in the
following $O$-terms depend only on $\sigma$. The number $|\PV(k-1,\sigma)|$ has the order $k^{\sigma-1}$, and only
$O(k^{\sigma-2})$ vectors of order $k$ or $k-1$ have a given entry at a given letter. By Lemma~\ref{lem:words} it is enough to
find a connected set $V\subseteq\PV(k-1,\sigma)$ that serves every $p\in\PV(k,\sigma)$ and has
$|\PV(k-1,\sigma)|/(\sigma-1)+O(k^{\sigma-2})$ elements.

Give the letters $a,b,c,\dots$ the weights $0,0,1,2,\dots,\sigma-2$ in $\mathbb Z_{\sigma-1}$. So every element of
$\mathbb Z_{\sigma-1}$ is the weight $\omega(x)$ of a letter $x$. Let $\omega(q)=\sum_xq_x\omega(x)$, and let $V_0$ be the
set of all $q\in\PV(k-1,\sigma)$ with $\omega(q)=0$.

\emph{Size.} Let $N_r$ be the number of all $q\in\PV(k-1,\sigma)$ with $\omega(q)=r$. If $q_c\ge1$, we exchange a letter $c$
for a letter $a$, and the weight decreases by $1$. This map is injective, and only $O(k^{\sigma-2})$ vectors have $q_c=0$. So
$N_r\le N_{r-1}+O(k^{\sigma-2})$ for all $r\in\mathbb Z_{\sigma-1}$. Going around the cycle $\mathbb Z_{\sigma-1}$ we see
that any two of the numbers $N_r$ differ by $O(k^{\sigma-2})$. Hence
$|V_0|=|\PV(k-1,\sigma)|/(\sigma-1)+O(k^{\sigma-2})$.

\emph{Service.} If there is a letter $x$ with $\omega(x)=\omega(p)$ and $p_x\ge2$, then $p-e_x\in V_0$, and $V_0$ serves $p$.
Let $B$ be the set of all other $p\in\PV(k,\sigma)$. For $p\in B$ every letter $x$ of weight $\omega(p)$ has $p_x\le1$, so
$|B|=O(k^{\sigma-2})$. As $k>\sigma$, there is also a letter $x$ with $p_x\ge2$. Choose one for every $p\in B$ and put
$p-e_x$ into a set $V_1$. Then $V_0\cup V_1$ serves every $p\in\PV(k,\sigma)$, and $|V_1|=O(k^{\sigma-2})$.

\emph{Connection.} The weight $\omega(q)$ does not depend on $q_a$ and $q_b$. So $V_0$ is a union of \emph{lines}: a line
$L(t)$ consists of all $q\in\PV(k-1,\sigma)$ whose entries at the letters other than $a$ and $b$ form a given vector $t$ of
weight $0$. A line is connected, since we can exchange letters $a$ for letters $b$ one by one. There are $O(k^{\sigma-2})$
lines. Let $t\ne0$, and let $|t|$ be the sum of its entries. There is a vector $t'\ne0$ of weight $0$ with
$|t'|\le\sigma-1$ and $t'\le t$ in every entry: if $|t|\le\sigma-1$, take $t'=t$. Otherwise choose $\sigma-1$ of the $|t|$
letters that $t$ counts and add up their weights one after the other. Two of the $\sigma$ partial sums, the empty one
included, are equal, and the letters between them give $t'$. Now start with some $q\in L(t)$ and exchange the letters of $t'$
one by one for letters $a$. This is a path in the grid from $L(t)$ to $L(t-t')$ with at most $\sigma-2$ vectors in between.
Put these into a set $V_2$. By induction on $|t|$ every line is connected with $L(0)$ in $V_0\cup V_2$, and
$|V_2|=O(k^{\sigma-2})$. Finally let $q\in V_1$ and $r=\omega(q)\ne0$. Take a letter $y$ with $q_y\ge1$ and a letter $z$ with
$\omega(z)=\omega(y)-r$. Then $z\ne y$, and $q-e_y+e_z$ is a neighbor of $q$ in $V_0$. Hence $V=V_0\cup V_1\cup V_2$ is
connected.
\end{proof}

\section{Exact values}\label{sec:exact}

If $\sigma\ge3$ and $k\ge4$, then \eqref{eq:edges} is never an equality, because the graph $G$ of Section~\ref{sec:share} contains
cycles near the vectors $(k-1)e_x$.

\begin{proposition}\label{prop:corners}
Let $\sigma\ge3$ and $k\ge4$. Every $k$-covering word $w$ over an alphabet with $\sigma$ letters satisfies
$|\Pi_{k-1}(w)|\ge(|\PV(k,\sigma)|-1)/(\sigma-1)+\sigma(\sigma-2)/2$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:words} the set $V=\Pi_{k-1}(w)$ serves every $p\in\PV(k,\sigma)$. First we show that $V$ contains
$(k-2)e_x+e_y$ for all letters $x$ and $y$, where $y=x$ is allowed. The vector $(k-1)e_x$ is in $V$, because it is the only
child of $ke_x$. For $y\ne x$ the vector $p=(k-1)e_x+e_y$ has the two children $(k-2)e_x+e_y$ and $(k-1)e_x=p-e_y$. The
second one alone does not serve $p$, because $p_y=1$. So the first one is in $V$.

Now fix $x$. For any two different letters $y$ and $z$ the vectors $(k-2)e_x+e_y$ and $(k-2)e_x+e_z$ have the common parent
$(k-2)e_x+e_y+e_z$. So $G$ contains a graph $G_x$ that arises from the complete graph on $\sigma$ vertices if every edge is
replaced by a path of length $2$. In the vertices of $G_x$ the entry at $x$ is at least $k-2\ge2$, and the other entries are
at most $1$. Hence the graphs $G_x$ for different letters $x$ have no vertex in common. A spanning tree of $G_x$ has
$\binom\sigma2-(\sigma-1)=\binom{\sigma-1}2$ edges less than $G_x$. If we replace all $\sigma$ graphs $G_x$ by spanning
trees, then $G$ stays connected. So we can subtract $\sigma\binom{\sigma-1}2$ on the left side of \eqref{eq:edges}, and this
gives the claim.
\end{proof}

For three letters the bound is $(k^2+3k+6)/4$. This proves the lower bound in Theorem~\ref{thm:three} for $k\ge4$. For
$k=3$ it holds because $\Pi_2(w)=\PV(2,3)$ has six elements. For $k=3,4,\dots,10$ the values in Theorem~\ref{thm:three} are
$6,9,12,15,19,24,29,34$, while the first bound in \eqref{eq:bound}, rounded up, gives $5,7,10,14,18,22,27,33$.

\subsection*{Rows and frames}
For the upper bound in Theorem~\ref{thm:three} we construct a connected set $V_k\subseteq\PV(k-1,3)$ that serves every
$p\in\PV(k,3)$ and has $\lceil(k^2+3k+6)/4\rceil$ elements. By Lemma~\ref{lem:words} this is enough. Let $T_n=\PV(n,3)$ and
$\one=e_a+e_b+e_c$. The vectors $ne_a,ne_b,ne_c$ are the \emph{corners} of $T_n$, and the vectors with an entry $0$ form its
\emph{boundary}, which consists of three \emph{sides}. We number the side between $ne_x$ and $ne_y$ as $v_0,\dots,v_n$ with
$v_t=(n-t)e_x+te_y$ and call $v_{t-1}$ and $v_t$ \emph{consecutive}. We call $W\subseteq T_n$ \emph{dominating} if every
$p\in T_{n+1}$ has a child in $W$.

Let $W\subseteq T_n$ be dominating. We \emph{add a row} to $W$ by going over to $(W+e_c)\cup R\subseteq T_{n+1}$, where $R$ is
a subset of the side between $(n+1)e_a$ and $(n+1)e_b$. We \emph{add a frame} to $W$ by going over to
$(W+\one)\cup R\subseteq T_{n+3}$, where $R$ is a subset of the boundary of $T_{n+3}$. In both cases $R$ has to contain the
corners that lie on this side or boundary and at least one of any two consecutive elements. For a frame, $R$ also has to
contain at least one of the two elements next to every corner.

\begin{lemma}\label{lem:frames}
Let $h=e_c$ and $n'=n+1$ for a row, and $h=\one$ and $n'=n+3$ for a frame.
\begin{enumerate}
\item[(a)] The new set $(W+h)\cup R$ is dominating.
\item[(b)] If $r\in R$, $r_x=0$ and $r+e_x-h$ has no negative entry, then $r+e_x$ has a child in $W+h$.
\item[(c)] Every component of the new set contains a component of $W+h$, and for $x\in\{a,b\}$ the component of $n'e_x$
contains $ne_x+h$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $p\in T_{n'+1}$. If $p-h$ has no negative entry, then $p-h\in T_{n+1}$ has a child $q\in W$, and $q+h$ is a child of $p$.
This proves (b). Otherwise the children of $p$ are a corner or two consecutive elements of the side or boundary, and one of
them is in $R$. This proves (a). By (b) every $r\in R$ has a neighbor in $W+h$, except for the corners in the case of a
frame, and these have a neighbor in $R$ that is not a corner. For $x\in\{a,b\}$ the vector $(n+1)e_x+h$ is a parent of the
corner $n'e_x$ in the case of a row, and of the two boundary elements next to this corner in the case of a frame. Its only
child in $T_n+h$ is $ne_x+h$. So by (b) the corner is connected with $ne_x+h$. This proves (c).
\end{proof}

Now we define dominating sets $W_n\subseteq T_n$. Let $W_0=T_0$ and $W_1=T_1$. For even $n\ge2$ we add a row to $W_{n-1}$ with
$R=\{v_0,v_2,v_4,\dots,v_n\}$. For odd $n\ge3$ we add a frame to $W_{n-3}$, where $R$ contains $v_0,v_1,v_3,v_5,\dots,v_n$
from every side and the last element of each side is the first element of the next one. All these sets are connected. Since
$R$ has $\frac12(n+2)$ or $\frac32(n+1)$ elements, $|T_{n+1}|-|T_n|=n+2$ and $|T_{n+1}|-|T_{n-2}|=3(n+1)$, the set $W_n$ has
$\lfloor\frac12|T_{n+1}|\rfloor$ elements. In the same way we get from $W'_2=\{2e_a,2e_b,e_b+e_c,2e_c\}$ dominating sets
$W'_n$ for $n=5,6,9,10,13,14,\dots$ with $\frac12|T_{n+1}|-1$ elements. Each of their components contains $ne_a$ or $ne_b$.

A dominating set $V\subseteq T_{k-1}$ serves every $p\in T_k$ if for all $q\in V$ and all $x$ with $q_x=0$ the vector $q+e_x$
has a second child in $V$. Indeed, if then $p$ has only one child $q=p-e_x$ in $V$, we have $q_x\ge1$ and $p_x\ge2$.

\emph{Odd $k$.} Let $V_3=T_2$. For odd $k\ge5$ we get $V_k$ if we add a frame to $W_{k-4}$, where $R$ contains
$v_0,v_1,v_3,v_5,\dots,v_{k-2},v_{k-1}$ from every side. So $R$ has $\frac32(k+1)$ elements. Since $|T_k|-|T_{k-3}|=3k$, the set
$V_k$ has $\lfloor\frac12(|T_k|+3)\rfloor=\lceil(k^2+3k+6)/4\rceil$ elements. It is connected. Let $q\in V_k$ and $q_x=0$. Then
$q\in R$. If $q$ is not a corner, then $q+e_x$ has a second child by Lemma~\ref{lem:frames}(b). If $q=(k-1)e_y$, the second
child is $(k-2)e_y+e_x$, which is next to the corner and in $R$. So $V_k$ serves every $p\in T_k$.

\emph{Even $k$.} Let $V_4=T_3\setminus\{\one\}$, and let $V_6$ be the set in Figure~\ref{fig:grid}. It is easy to check that
they are connected and serve every $p$. Let $k\ge8$ and $m=k-2$. First we add a frame to $W_{k-5}$ if $k$ is a multiple of $4$,
and to $W'_{k-5}$ otherwise. Here $R$ contains $v_0,v_2,v_4,\dots,v_m$ from the side between $v_0=me_a$ and $v_m=me_b$, and
$v_0,v_1,v_3,v_5,\dots,v_{m-1},v_m$ from the two other sides. We get a dominating set $V'\subseteq T_m$, and each of its
components contains $me_a$ or $me_b$. Then we add a row to $V'$. With $w_t=(m+1-t)e_a+te_b$ let $R$ consist of
$w_0,w_1,w_3,w_5,\dots,w_{2s-1}$ and $w_{2s},w_{2s+2},w_{2s+4},\dots,w_m,w_{m+1}$. Here $w_{2s-1}$ is a neighbor of
$v_{2s-2}+e_c$, $w_{2s}$ is a neighbor of $v_{2s}+e_c$, and $w_{2s-1}$ and $w_{2s}$ are neighbors. If $V'$ has two components,
we choose $s$ such that $v_{2s-2}$ and $v_{2s}$ are in different ones. If $V'$ is connected, let $s=1$. So the new set $V_k$ is
connected. We have added $\frac12(3m+4)+\frac12(m+6)=2k+1$ elements, and
$|T_k|-|T_{k-4}|=4k-2$. So $V_k$ has $\frac12(|T_k|+3)$ elements if $k$ is a multiple of $4$, when $|T_k|$ is odd, and
$\frac12(|T_k|+2)$ elements otherwise, when $|T_k|$ is even. This is $\lceil(k^2+3k+6)/4\rceil$ again.

Let $q\in V_k$ and $q_x=0$. We need a second child of $q+e_x$. If $q$ is in the row and $x=c$, it exists by
Lemma~\ref{lem:frames}(b). If $q$ is in the row and $x\ne c$, then $q$ is $w_0$ or $w_{m+1}$, and $w_1$ or $w_m$ is the second
child. Otherwise $q=q'+e_c$ with $q'\in V'$, $q'_x=0$ and $x\ne c$. If $q'$ is not a corner of $T_m$, we use
Lemma~\ref{lem:frames}(b) for the frame. If $q'=me_c$, the second child is $(m-1)e_c+e_x+e_c$. If $q'$ is $me_a$ or $me_b$, it
is $w_1$ or $w_m$. This completes the proof of Theorem~\ref{thm:three}. \qed

\subsection*{More than three letters}
For $\sigma\ge4$ and large $k$ we do not know the minimum, not even whether its difference from the bound in
Proposition~\ref{prop:corners} is bounded for fixed $\sigma$. For $\sigma=4$ and $k=5$ the minimum is $24$, as a search through
all connected sets shows, while the proposition gives $23$.

For $k=4$ the question is equivalent to a Tur\'an problem. Let $V\subseteq\PV(3,\sigma)$ serve every $p\in\PV(4,\sigma)$. As in
the proof of Proposition~\ref{prop:corners}, $V$ contains the set $U$ of all $2e_x+e_y$, where $y=x$ is allowed. This set is
connected and serves all $p$ in which some letter occurs twice. The other elements of $\PV(3,\sigma)$ are the vectors
$e_x+e_y+e_z$ with three different letters, that is, the triples of letters. They have neighbors in $U$, so $V$ is connected in
any case. If $x,y,z,t$ are four different letters, then $V$ serves $e_x+e_y+e_z+e_t$ if and only if at most two of the four
triples in $\{x,y,z,t\}$ are missing in $V$. So $\mincov(4,\sigma)=1-\ex(\sigma)/\binom{\sigma+2}3$, where $\ex(\sigma)$ is
the largest number of triples in a set of $\sigma$ elements such that no four elements contain three of the triples. Frankl
and F\"uredi proved that the limit of $\ex(\sigma)/\binom\sigma3$ for $\sigma\to\infty$ is at least $2/7$, and Mubayi
\cite{Mubayi} conjectured that it is $2/7$. As far as we know, this is still open \cite{LMP}.

\section{The second question}\label{sec:covset}

\begin{proof}[Proof of Theorem~\ref{thm:covset}]
Let $w$ be $k$-covering for some $k\ge2$. For every letter $x$ the word $x^k$ is a factor of $w$, so $x$ and $xx$ are
factors. For two different letters $x$ and $y$ the vector $(k-1)e_x+e_y$ belongs to a factor that contains both $x$ and $y$
and no other letter. So $xy$ or $yx$ is a factor of $w$. Hence $w$ is $1$-covering and $2$-covering, and the condition is
necessary.

For $K=\emptyset$ take the word $a$, and for $K=\{1\}$ a word that contains every letter once. Now let $\{1,2\}\subseteq K$,
and let $J$ be the largest element of $K$. A \emph{run} of $x$ in a word is a factor $x^q$ with $q\ge1$ that is not
contained in a longer factor of this form. We call a word \emph{good} if (G1) every run of $b$ and every run of $c$ has
length at least $2$, (G2) every run of $a$ has length at most $J$, and (G3) for every run $a^q$ that has a run of $b$ on one
side and a run of $c$ on the other side we have $q+2\in K$.

Let $w$ be good. We show that $\covset(w)\subseteq K$. For $k>J$ the word $a^k$ is not a factor of $w$ by (G2), so $w$ is not
$k$-covering. Let $3\le k\le J$ and $k\notin K$. Suppose that $w$ has a factor $u$ with the Parikh vector $(k-2)e_a+e_b+e_c$.
If the only letter $b$ of $u$ were not its first or last letter, it would be a run of length $1$ in $w$, against (G1). The same
holds for $c$. So $u$ is $ba^{k-2}c$ or $ca^{k-2}b$, and (G3) gives $k\in K$, a contradiction.

It remains to find a good word that is $j$-covering for all $j\in K$. It is enough to find for all $j\in K$ and
$p\in\PV(j,\sigma)$ a good word $w_p$ that begins and ends with $bb$ and has a factor with the Parikh vector $p$. The product
of all these words is good, because where two of them meet only two runs of $b$ are joined. Let $D$ be the product of the
powers $x^{p_x}$ over all letters $x$ other than $a,b,c$. Let
\[
  w_p=\begin{cases}
    bb\cdot b\,a^{p_a}D\,c\cdot ccbb&\text{if }p_b=p_c=1,\\
    \lambda\cdot a^{p_a}D\,c^{p_c}\,b\cdot bb&\text{if }p_b=1\text{ and }p_c\ne1,\\
    \lambda\cdot a^{p_a}D\,b^{p_b}\,c^{p_c}\cdot\rho&\text{if }p_b\ne1.
  \end{cases}
\]
The factor between the dots has the Parikh vector $p$. Here $\rho=ccbb$ if $p_c\ge1$ and $\rho=bb$ if $p_c=0$. Moreover,
$\lambda=bbcc$ if $p_a\ge1$ and $a^{p_a}$ is followed by the letter $c$, and $\lambda=bb$ in all other cases. Condition (G1)
holds: a letter $b$ or $c$ at an end of the factor between the dots is part of a longer run, and inside this factor there
are only runs $b^{p_b}$ with $p_b\ne1$ and $c^{p_c}$ with $p_c\ne1$. Condition (G2) holds since $p_a\le j\le J$. Condition
(G3) concerns the run $a^{p_a}$ if $p_a\ge1$. In the first case it is followed by $c$ only if $D$ is empty, and then
$p_a+2=j\in K$. In the other cases, if it is followed by $b$ or $c$, then $\lambda$ ends with the same letter.
\end{proof}

For example, the word $aaaabbbbccacaabbcccc$ is $4$-covering, but it has no factor of length $3$ that contains $a$, $b$ and
$c$. So its covset is $\{1,2,4\}$. No shorter word over three letters has this property.

\section{The third question}\label{sec:length}

\begin{proof}[Proof of Theorem~\ref{thm:length}]
The lower bound is a case of \cite[Theorem 4]{BLS}. We repeat the argument. The sum of the entries $p_x$ over all
$p\in\PV(3,\sigma)$ is the same for every letter $x$, so it is $M=3|\PV(3,\sigma)|/\sigma=\binom{\sigma+2}2$. Let $w$ be
$3$-covering, and choose for every $p\in\PV(3,\sigma)$ a factor of length $3$ with the Parikh vector $p$. Every occurrence of
$x$ in $w$ lies in at most three of these factors, so there are at least $M/3$ occurrences. For $\sigma=3m$ we have
$M=\frac12(3m+2)(3m+1)=\frac92m(m+1)+1$, which has the remainder $1$ modulo $3$. So every letter occurs at least $(M+2)/3$
times, and the length of $w$ is at least $\sigma(M+2)/3=\binom{\sigma+2}3+\frac{2\sigma}3$.

For the upper bound we start with a cyclic word $C$ of length $\binom{\sigma+2}3-\frac\sigma3$ whose factors of length $3$
have different Parikh vectors. Chen, Wong, Lo and Wong \cite[Theorem 4]{CWLW} constructed such a word for every multiple
$\sigma$ of $3$. So $\sigma/3$ vectors of $\PV(3,\sigma)$ are missing in $C$. Every occurrence of a letter $x$ in $C$ lies in
three factors, so the sum of the entries $p_x$ over the vectors that occur is a multiple of $3$. Since $M$ has the remainder
$1$, the sum of the entries $p_x$ over the missing vectors is at least $1$. The sum of all entries of the missing vectors is
$\sigma$, so this sum is exactly $1$ for every letter $x$. This means that the missing vectors are $e_x+e_y+e_z$ for
$\sigma/3$ disjoint triples $\{x,y,z\}$.

Let $\{x,y,z\}$ be one of these triples. The vector $2e_x+e_y$ occurs in $C$, so $x$ and $y$ are next to each other at some
place in $C$. We choose such a place, name the two letters such that $xy$ is a factor there, and replace this factor by
$xyzxy$. All Parikh vectors of factors of length $3$ that occurred before still occur, and the new factors $xyz$, $yzx$ and
$zxy$ have the missing vector. We do this for all triples. The chosen places do not overlap, because the triples are disjoint.
Since $3$ letters are added $\sigma/3$ times, we get a cyclic word of length $\binom{\sigma+2}3+\frac{2\sigma}3$ in which every
vector of order $3$ occurs. Finally we cut it between the letters $y$ and $z$ of one of the factors $xyzxy$. The resulting word
begins with $zxy$ and ends with $xy$. It has lost only the factors $xyz$ and $yzx$, and their Parikh vector belongs to $zxy$,
too. So it is $3$-covering.
\end{proof}

For $\sigma=6$ this gives the following $3$-covering word of length $60$:
\begin{center}
\texttt{fdececbddccfbadadfbfbeadcfeeedddfffeaaabcabbbcccaaffcaeebbde}
\end{center}
Shortest words can also be built directly, as Euler circuits in a transition graph. This is the method of Jackson
\cite{Jackson} and Hurlbert \cite{Hurlbert} for universal cycles of sets, which Hurlbert, Johnson and Zahl \cite{HJZ} used for
multisets. One of our programs builds words in this way.

\section{Programs}\label{sec:programs}

Two short Python programs accompany this paper as ancillary files. They share no code, and the proofs do not use them. Only two
remarks without proof rest on them: the value $24$ in Section~\ref{sec:exact} and the last sentence of
Section~\ref{sec:covset}. The program \file{verify.py} builds the words of all proofs for small $\sigma$ and
$k$, tests them from the definitions, and compares the theorems with a search through all connected sets for $13$ pairs
$(\sigma,k)$. The program \file{second\_check.py} tests the same statements by other methods and on random words.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}